\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{
  pdftitle={Counting triangles with interlacing rows},
  pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, Liam Kruer},
  pdfsubject={An exact row-transfer formula for Clark Kimberling's Problem 18},
  pdfkeywords={interlacing triangles, inclusion-exclusion, enumeration, transfer matrices}
}
\newtheorem{theorem}{Theorem}[section]
\numberwithin{equation}{section}
\newcommand{\one}{\mathbf{1}}

\title[Counting triangles with interlacing rows]{Counting triangles with interlacing rows}
\author[W. Howe]{Will Howe}
\author[G. Huffman]{Grant Huffman}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\author[L. Kruer]{Liam Kruer}
\date{November 19, 2026}
\thanks{The authors acknowledge assistance from OpenAI Codex in mathematical exploration, checking, and manuscript preparation.}

\begin{document}
\begin{abstract}
We give an exact formula for the number of ways to arrange the first
\(n(n+1)/2\) positive integers in \(n\) triangular rows so that every
parent lies strictly between its two children. The smallest and largest
labels occur in the bottom row. Fixing their positions leaves a sequence
of row counts with repeated interior labels allowed. Inclusion--exclusion
over those labels recovers the desired count and its refinement by the
positions of both extrema.
\end{abstract}
\maketitle

\section{Introduction}
Clark Kimberling's Problem~18 \cite{kimberling} asks for the number \(T_n\)
of fillings of rows of lengths \(1,2,\ldots,n\) with the integers
\(1,\ldots,M\), where \(M=n(n+1)/2\), each used once. Each parent is
required to lie strictly between its two children, in either order.
Reflected configurations are counted separately when they differ. James B.
Sidoli \cite{sidoli} gives an enumeration in terms of linear extensions of
posets. We obtain a formula using integer matrices indexed by rows.

Write \([M]=\{1,\ldots,M\}\). For \(1\le r<n\), let \(H_r\) have rows
indexed by \(y\in[M]^{r+1}\), columns indexed by \(x\in[M]^r\), and entries
\begin{equation}\label{eq:transfer}
 H_r(y,x)=\prod_{j=1}^{r}\one\{(x_j-y_j)(x_j-y_{j+1})<0\}.
\end{equation}
For \(2\le k\le M\), let \(b_k\) be the indicator vector of bottom rows in
\([k]^n\) in which \(1\) and \(k\) each occur exactly once, extended by zero
to \([M]^n\). Let \(\one_M\) be the length-\(M\) vector of ones.

\begin{theorem}\label{thm:main}
We have \(T_1=1\). For every \(n\ge2\),
\begin{equation}\label{eq:main}
 T_n=\sum_{k=2}^{M}(-1)^{M-k}\binom{M-2}{k-2}\,
             b_k^{\top}H_{n-1}\cdots H_1\one_M .
\end{equation}
For fixed distinct bottom positions \(i,j\), restricting \(b_k\) to rows
with \(y_i=1\) and \(y_j=k\) gives the number of fillings with \(1\) in
position \(i\) and \(M\) in position \(j\).
\end{theorem}

\begin{proof}
First allow repeated labels subject to the strict comparisons
in~\eqref{eq:transfer}. For a row \(y\) of length \(r\), the \(y\)-entry of
\(H_{r-1}\cdots H_1\one_M\) counts the admissible fillings above \(y\).
At length one there is one empty filling. Each multiplication sums over
all possible choices of the row immediately above \(y\), counting each
completion once.

A global minimum above the bottom row would have a smaller child, and a
global maximum above that row would have a larger child. Consequently
both extrema lie in the bottom row, and a bottom row in \([k]^n\) forces
the entire triangle to use labels from \([k]\).

Require \(1\) and \(M\) each to occur once in a triangle on \([M]\), and
apply inclusion--exclusion to the events that an interior label is absent.
Forbidding a fixed set of \(M-k\) interior labels leaves a totally ordered
alphabet of size \(k\). Its order-preserving bijection with \([k]\) takes
the extrema to \(1,k\) and preserves every strict comparison. The number of
fillings for this choice is \(b_k^{\top}H_{n-1}\cdots H_1\one_M\).
There are \(\binom{M-2}{k-2}\) such choices. Every surviving filling uses
all \(M\) labels in \(M\) cells and therefore uses each label once. This
proves~\eqref{eq:main}. The relabeling preserves the positions of the two
extrema, proving the refinement.
\end{proof}

\section{Evaluation and checks}
Put \(F_1(x)=1\). For each \(y\in[M]^{r+1}\), let
\(\ell_j=\min(y_j,y_{j+1})\) and \(u_j=\max(y_j,y_{j+1})\). The row
transfer has the form
\begin{equation}\label{eq:box}
 F_{r+1}(y)=
   \sum_{\ell_1<x_1<u_1}\cdots\sum_{\ell_r<x_r<u_r}F_r(x).
\end{equation}
If some \(u_j-\ell_j\le1\), the sum is zero. Otherwise, tabulate
\(P_r(t)=\sum_{x\le t}F_r(x)\), where \(x\le t\) means
\(x_j\le t_j\) for every \(j\).
The rectangular sum in~\eqref{eq:box} uses \(2^r\) values of \(P_r\).
In coordinate \(j\) use \(u_j-1\) or \(\ell_j\), with a minus sign for
each lower index chosen.

Tabulate \(F_1,\ldots,F_{n-1}\) one row length at a time. For the last
row, choose the positions of \(1\) and \(k\), fill its remaining \(n-2\)
positions from \(\{2,\ldots,k-1\}\), and evaluate~\eqref{eq:box} at those
rows. There are at most \(n(n-1)M^{n-1}\) queries over all \(k\), with
the empty-tuple convention for \(n=2\). Earlier tables each have at most
\(M^{n-1}\) entries, and a prefix table takes \(r\) one-dimensional passes.
The total cost is \(O(n^3 2^n M^{n-1})\) integer operations with
\(O(M^{n-1})\) stored integers. Each integer needs \(O(M\log M)\) bits.
This gives \(\exp(O(\sqrt M\log M))\) operations in the number of cells.

\subsection{Small cases}
For \(n=3\), the five scalar counts in~\eqref{eq:main}, in order
\(k=2,\ldots,6\), are \(0,0,0,10,60\). Thus \(T_3=60-4\cdot10=20\).
For \(n=4\), take the bottom position of \(1\) as the row index and the
bottom position of \(10\) as the column index. The refined counts are
\[
 \begin{pmatrix}
 0&160&110&68\\160&0&264&110\\110&264&0&160\\68&110&160&0
 \end{pmatrix},
 \qquad T_4=1{,}744.
\]
Direct permutation enumeration agrees through \(n=4\). A second check
inserts labels in increasing order and marks the occupied cells after
each insertion. Whenever both children have the same mark, their parent
must have that mark. Imposing this at every step is equivalent to strict
interlacing of the final distinct labels. The two methods agree through
\(n=6\), giving \(1,\ 2,\ 20,\ 1{,}744,\ 2{,}002{,}568,\ 42{,}263{,}042{,}752\),
as recorded in OEIS A347608~\cite{oeis}.

OpenAI Codex assisted with the derivation, computational checks, and preparation of this note.

\end{document}